\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=28mm,top=26mm,bottom=27mm,headheight=14pt]{geometry}
\usepackage{xcolor}
\definecolor{ink}{RGB}{26,64,96}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
  pdftitle={The Hurder-Vogt frame orbit in all codimensions under a connectivity hypothesis},
  pdfauthor={Nuutti Kuosa}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}

\newcommand{\fib}{\operatorname{hofib}}
\newcommand{\htimes}{\mathbin{\times^h}}
\newcommand{\hocolim}{\operatorname*{hocolim}}
\newcommand{\wh}{\widehat}
\newcommand{\comp}[1]{#1^{\wedge}_p}
\newcommand{\htq}{\mathrm{HT}_q}
\newcommand{\orb}{\mathcal R_p(G)}
\newcommand{\disc}{\delta}
\newcommand{\cls}{B\Gamma_q^{+,\infty}}
\title{\vspace{-2em}\bfseries\LARGE The Hurder--Vogt frame orbit in all codimensions\\[3pt] under a connectivity hypothesis}
\author{\href{https://orcid.org/0009-0003-4770-6289}{Nuutti Kuosa}}
\date{\small Version 2 \quad 22 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We give a connectivity criterion for contracting the Hurder--Vogt frame
orbit in the original framed space. It suffices that the framed fiber
be connected through the largest rational homotopy degree of $\SO(q)$.
For $q\ge3$ the bound is sharp for general maps admitting sections after
completion at every prime. Assuming the smooth
Haefliger--Thurston conjecture, for which a public manuscript of
Rshin2024 reports a proof, we obtain integral, unstable null-homotopy
in every codimension for
smooth germs and for germs of every positive integer differentiability
class. We identify the homotopy fiber in the formal statement
with the oriented framed fiber up to weak equivalence.
In codimension six the classical connectivity bound alone suffices.
\end{abstract}

\section{The frame orbit}\label{intro}
On $\SO(q)\times\R^q$ consider the product foliation and the foliation
whose leaves are the graphs $g\mapsto gu$, one for each $u\in\R^q$.
Both have the zero section as a leaf. The change of coordinates
$(g,u)\mapsto(g,gu)$ takes the first foliation to the second, but rotates
the normal frame. Can one join the two germs along the zero section
through Haefliger structures while keeping the standard framing at
both ends? This is the Hurder--Vogt question
\cite[F.2.1]{Langevin}, \cite[Problem 14.3]{Hproblems},
\cite[Question 9.2]{NY}.

Let $\Gamma_q^{+,\infty}$ be the \'etale groupoid of germs of
orientation-preserving smooth local diffeomorphisms of $\R^q$.
We use fat realizations of groupoid nerves \cite[Definition 2.6]{Car}.
For the weakly equivalent models of Haefliger's space, see
\cite[\S2]{Hflat}. Put
\[
 G=\SO(q),\qquad B=BG,\qquad
 \nu_q\colon E_q=\cls\longrightarrow B,\qquad F_q=\fib(\nu_q).
\]
Here $\nu_q$ is induced by the derivative, using the equivalence
$B\SO(q)\simeq B\GL_q^+(\R)$. Pulling the universal principal right
$G$-bundle $EG\to B$ back to $E_q$ gives a model $E_q\times_B EG$
for $F_q$. In this model the question asks whether the orbit
\[
 i_q\colon G\longrightarrow F_q,\qquad g\longmapsto xg,
\]
is null-homotopic. Indeed the change of coordinates above changes the
trivialization by the tautological rotation, or its inverse under the
opposite convention. The choice of $x$ is immaterial in a path-connected
fiber. Lifting loops in $B$ to $EG$ identifies the connecting map
$\Omega B\to F_q$ with this orbit under $\Omega B\simeq G$, up to the
same inversion.

For $q\ge2$ write $d_q=\max\{j:\pi_j(G)\otimes\Q\ne0\}$. By Lemma~\ref{spheres},
\begin{equation}\label{degrees}
 d_q=\begin{cases}
  1 & q=2,\\
  2q-3 & q\ge3\text{ odd},\\
  2q-5 & q\ge4\text{ even}.
 \end{cases}
\end{equation}
A $c$-connected space is path connected and has $\pi_j=0$ for
$1\le j\le c$. We work with CW homotopy types. Completion at $p$ means
mod-$p$ homology localization of nilpotent spaces.

\begin{theorem}[Connectivity criterion]\label{main}
Let $q\ge2$. If $F_q$ is $d_q$-connected, then
$[i_q]=0$ in $[\SO(q),F_q]_*$. More generally, suppose that
$\nu\colon E\to B\SO(q)$ has $d_q$-connected homotopy fiber $F$ and
that $\comp{\nu}$ admits a homotopy section for each prime $p$. Then
the connecting map $\SO(q)\to F$ is null-homotopic. No compatibility
between sections at different primes is required.
\end{theorem}

The abstract criterion is sharp for every $q\ge3$
(Proposition~\ref{sharp}). For the smooth classifier the sections come
from linear germs. In particular the only connectivity assumption in the
first assertion concerns the given codimension.

\begin{corollary}[Haefliger--Thurston implies Hurder--Vogt]\label{ht}
For each $q\ge1$, the smooth Haefliger--Thurston conjecture $\htq$
that $F_q$ is $2q$-connected implies ordinary nullity of $i_q$.
\end{corollary}
\begin{proof}
For $q\ge2$ we have $2q>d_q$. For $q=1$ the group is trivial.
\end{proof}

\begin{corollary}[Codimension six]\label{six}
The smooth orbit $\SO(6)\to F_6$ is null-homotopic unconditionally.
The same holds for the $C^r$ orbit for each integer $r\ge1$.
\end{corollary}
\begin{proof}
The classical Mather--Thurston connectivity bound is $q+1$ for $F_q$
\cite[Theorem 3.3]{Hflat}. The rational degrees of $\SO(6)$ are
$3,5,7$, so $6+1=d_6$. Theorem~\ref{main} applies at equality.
The change of regularity is proved in Section~\ref{applications}.
\end{proof}

The conclusion is integral and unstable. The homotopy need not respect
the action. The distinction between the dimension of $G$ and its
largest rational homotopy degree is substantial already for $\SO(6)$,
which has dimension $15$. In ranks five and seven the classical bounds
$6$ and $8$ fall short of $d_5=7$ and $d_7=11$, respectively.

\paragraph{Application in all codimensions.}
Use $E_q^r,F_q^r,\nu_q^r,i_q^r$ for the corresponding objects
defined by $C^r$ germs. We take the orbit at the origin with its
standard frame. Consider the smooth Haefliger--Thurston hypothesis
\cite[Question 9.1]{NY} in the form stated in
\cite[Theorem 1.1]{Smooth}.
\begin{quote}
\textbf{(S)} For the groupoid of all smooth germs on $\R^q$,
the homotopy fiber of the derivative over the vertex of $B\GL_q(\R)$
is $2q$-connected.
\end{quote}

\begin{theorem}[Conditional Hurder--Vogt theorem]\label{all}
Assume \textup{(S)} in codimension $q\ge1$. For every
$r\in\{1,2,\ldots,\infty\}$, the map
\[
 i_q^r\colon\SO(q)\longrightarrow F_q^r
\]
is null-homotopic. In particular there is an equivalence of spaces
\[
 \Omega E_q^r\simeq \SO(q)\times\Omega F_q^r.
\]
The null-homotopy is integral and unstable.
\end{theorem}

Version~1 \cite{V1} established Theorem~\ref{main} and
Corollaries~\ref{ht} and~\ref{six}, including the change of regularity
in rank six. It also gave the loop space splitting.
Here we compare the models, apply the same change of regularity
to the implication in Corollary~\ref{ht} and extend the abstract
sharpness example to ranks three and four. The criterion and the rank-six
argument are independent of (S).

\paragraph{Strategy.}
Hurder's product argument \cite[Theorem 1.1 and \S2]{Hproduct}
contracts an orbit on successive factors of a product parametrizing
the group. Here multiplication of suitable spheres gives only a rational
equivalence. To use it, we construct an equivariant map $A\to F$ from a
rational space carrying a genuine orbit over the integral one. This costs
one degree of connectivity. At the endpoint the last sphere survives
in $A$, but compactness reduces the problem to a single integral sphere
in $F$.

\section{Sections from discrete rotations}\label{discrete}

Write $G^\disc$ for $G$ with the discrete topology and
$\epsilon\colon B(G^\disc)\to BG$ for the comparison. Taking germs at $0$ of
linear rotations defines a functor from the discrete group $G^\disc$
to $\Gamma_q^{+,\infty}$. Differentiating gives
\[
 B(G^\disc)\xrightarrow{\lambda} E_q\xrightarrow{\nu_q} B,
 \qquad \nu_q\lambda\simeq\epsilon .
\]

\begin{lemma}\label{discretelift}
Suppose $E$ is simply connected and $\epsilon$ lifts up to homotopy
through $\nu\colon E\to B$. For each prime $p$ there is a homotopy
section of $\comp{\nu}\colon\comp E\to\comp B$.
\end{lemma}

\begin{proof}
We first construct $f\colon X_p\to B(G^\disc)$ such that $\epsilon f$
is a mod-$p$ homology equivalence. This works for any compact connected
Lie group $G$. For the classical homology splitting see
Milnor \cite[Theorem 1]{Milnor}, and for characteristic classes see
Bott and Heitsch \cite{BH}.

Use a skeleton of the orbit category $\orb$ of $p$-stubborn subgroups.
Here $P$ is closed, $P^0$ is a torus, $P/P^0$ is a finite $p$-group
and $N_G(P)/P$ is finite with trivial normal $p$-core. As recalled
before Definition 2.2 of \cite{JMO}, the morphism sets consist of
all $G$-maps of orbits and are finite. Thus the mapping spaces are
discrete. The Jackowski--McClure--Oliver decomposition there gives
a mod-$p$ homology equivalence
\[
 Y_p=\hocolim_{G/P\in\orb} EG\times_G(G/P)\longrightarrow BG .
\]
On this same ordinary category compare the diagrams
\[
 E(G^\disc)\times_{G^\disc}(G/P)^\disc
       \longrightarrow EG\times_G(G/P).
\]
Use functorial bar models $EH=|[n]\mapsto H^{n+1}|$ for these groups.
The maps are induced by $E(G^\disc)\to EG$ and the identity on cosets.
Each orbit map acts on the left by its underlying function, so the
comparison is strictly natural, including for automorphisms. The
projections commute with $\epsilon$. Let $X_p$ be the homotopy colimit
on the left and $f$ its projection to $B(G^\disc)$.

Objectwise the map is $E(G^\disc)/P^\disc\to EG/P$, a model of
$B(P^\disc)\to BP$. It is a mod-$p$ homology equivalence by
\cite[Lemma 3]{Milnor}, since $P^0$ is solvable. To recall the argument
for $U=P^0=\R^a/\Z^a$, the homotopy fiber of $B(U^\disc)\to BU$
is the bundle $E(U^\disc)\times_{U^\disc}U$. It is the quotient of
$E(U^\disc)\times\R^a$ by $(e,t)v=(e\bar v,t-v)$ for $v\in(\R^a)^\disc$.
A covering sheet in the first factor times a ball of radius $1/4$ in
the second is disjoint from all nonidentity translates. Indeed,
nonlattice elements move the sheet and nonzero lattice vectors move
the ball off itself. The covering space is contractible. Passing to the
filtered union of finitely generated free subgroups gives integral
homology $\bigwedge_{\Z}^j\R^a\cong\bigwedge_{\Q}^j\R^a$ for $j>0$.
Thus the fiber is mod-$p$ acyclic and the torus comparison follows.

For $\pi=P/U$, compare the bundles
$(E(P^\disc)\times E\pi)/P^\disc\to (EP\times E\pi)/P$ over $B\pi$.
On fibers this is the torus comparison. It identifies the local
coefficient systems, so the Serre spectral sequence gives the result for $P$.

In the simplicial replacement, degeneracies include open and closed
summands. The first-quadrant homology spectral sequence therefore
gives a mod-$p$ homology equivalence $X_p\to Y_p$. Thus $\epsilon f$
is one as well. In particular $X_p$ is connected. We use CW models.

Compose $f$ with the given lift to obtain $h\colon X_p\to E$.
For the completion units $\eta_{Z,p}$, the map $j=\eta_{B,p}\nu h$
is a mod-$p$ homology equivalence. By
\cite[Definitions 10.2.1--10.2.3, Remark 10.2.4 and Theorem 10.3.4]{MP},
precomposition with $j$ gives bijections on homotopy classes into
$\comp E$ and $\comp B$. Both targets remain simply connected
\cite[Theorem 11.1.2]{MP}, so these bijections hold for free classes
as well \cite[Lemma 1.4.2]{MP}. The first gives
$s_p\colon\comp B\to\comp E$ with $s_pj\simeq\eta_{E,p}h$.
By naturality $\comp{\nu}s_pj\simeq j$, so the second gives
$\comp{\nu}s_p\simeq\mathrm{id}$. No nilpotence assumption on $X_p$
or $B(G^\disc)$ enters this step.
\end{proof}

Alternatively, in Broto--Levi--Oliver \cite[proof of Proposition 9.12,
step (b), pp.~400--401]{BLO}, the discrete transporter subcategory
$\widetilde{\mathcal L}_S^c(G)$ before quotienting by $\nu_{p'}$ maps
to the one-object category of $G^\disc$ by $g\mapsto g$.
The resulting composite $\epsilon f$ becomes an equivalence after
Bousfield--Kan $p$-completion, hence is a mod-$p$ homology equivalence
by \cite[Lemma I.5.5]{BK}. The same localization argument applies.
For completed Thom spectra in even rank compare Nariman
\cite[Lemma 5.19]{Nstable}.

\section{An equivariant lift to a rational space}\label{rational}

Consider now any map $\nu\colon E\to B$ with $c$-connected homotopy
fiber $F$, where $c\ge3$. Suppose that there is a homotopy section
of $\comp{\nu}$ at each prime. The spaces $E$ and $B$ are simply
connected. Put
\[
 \wh Z=\prod_p\comp Z,\qquad
 \eta_Z=(\eta_{Z,p})_p\colon Z\longrightarrow\wh Z,\qquad
 K=\fib(\wh\nu\colon\wh E\longrightarrow\wh B).
\]
Taking products of the sections and their homotopies gives a homotopy
section $\wh s$ of $\wh\nu$.

\begin{lemma}\label{K}
The space $K$ is $c$-connected.
\end{lemma}
\begin{proof}
For simply connected $Z$, completion preserves simple connectivity.
For $n\ge2$, \cite[Theorems 11.1.1--11.1.2]{MP} gives the natural
exact sequence
\[
 0\longrightarrow \operatorname{Ext}^1_{\Z}(P_p,\pi_n Z)
 \longrightarrow \pi_n(\comp Z)
 \longrightarrow \operatorname{Hom}_{\Z}(P_p,\pi_{n-1}Z)
 \longrightarrow 0 ,
 \qquad P_p=\Z[1/p]/\Z .
\]
The fiber sequence for $\nu$
gives isomorphisms on homotopy groups through degree $c$. Applying
this to both outer terms gives the same isomorphisms after completion
and hence for $\wh\nu$. Even an unbased section gives surjectivity
in degree $c+1$ by simple connectivity.
The homotopy exact sequence for $\wh\nu$ proves the claim.
\end{proof}

\begin{lemma}\label{lift}
There is a $(c-1)$-connected rational space $A$ with a right $G$-action
and an equivariant map $v\colon A\to F$ in principal bundle models.
In particular an orbit $a\colon G\to A$ satisfies $va\simeq i$,
where $i$ denotes the connecting orbit of $\nu$.
\end{lemma}

\begin{proof}
Let $b_0$ be the basepoint of $B$. Fix a based naturality homotopy
$H$ in the square
\begin{equation}\label{square}
 \begin{array}{ccc}
 E &\xrightarrow{\eta_E}&\wh E\\
 {\scriptstyle\nu}\downarrow &&\downarrow{\scriptstyle\wh\nu}\\
 B &\xrightarrow{\eta_B}&\wh B ,
 \end{array}
 \qquad H\colon\wh\nu\eta_E\simeq\eta_B\nu .
\end{equation}
Model $D=B\htimes_{\wh B}\wh E$ by triples $(z,w,\alpha)$ with
$\alpha$ a path from $\wh\nu(w)$ to $\eta_B(z)$. Projection to $z$
pulls back the mapping-path fibration of $\wh\nu$ and has fiber
$K$ at $b_0$. The section homotopy for $\wh s$ gives a section
$s\colon B\to D$. Define
\[
 k\colon E\longrightarrow D,\qquad
 k(e)=\bigl(\nu(e),\eta_E(e),H(e,-)\bigr).
\]
Then $k$ lies strictly over $B$ and induces the fiber map $F\to K$
of \eqref{square}. Indeed a path $\lambda$ from $\nu(e)$ to $b_0$
gives $H(e,-)*(\eta_B\circ\lambda)$ by concatenation.

To form $C=E\htimes_D B$ over $B$, factor $s$ as
\[
 B\xrightarrow{\sim} P(s)=\{(b,\omega)\in B\times D^I:\omega(1)=s(b)\}
 \xrightarrow{\mathrm{ev}_0}D .
\]
The first map uses constant paths and the second is a fibration.
Give $P(s)$ its structure map via $\mathrm{ev}_0$ and $D\to B$.
Then $C=E\times_D P(s)$ projects to $E$ by a map $r$ over $B$.

Pullback along $EG\to B$ preserves pullbacks, fibrations and,
by the bundle homotopy sequences, weak equivalences. Thus it
preserves this homotopy pullback. As $EG$ is contractible, this
computes the homotopy fiber on each object. Choosing a point of
$EG$ over $b_0$ gives $F\to K\leftarrow *$ with point $s(b_0)$. Joining this point to
the basepoint in $K$ gives $C\times_B EG\simeq\fib(F\to K)$
on underlying spaces. This is $(c-1)$-connected by Lemma~\ref{K}
and the hypothesis on $F$.

Choose a CW approximation $j\colon C'\to C$ and give $C'$ the
structure map $\nu rj\colon C'\to B$. Use the actual bundle pullbacks
\[
 A=C'\times_B EG,\qquad F=E\times_B EG,\qquad
 v(z,w)=(rj(z),w).
\]
As above $A\to C\times_B EG$ is a weak equivalence. Both
numerable bundles are Hurewicz fibrations with base and fiber of
CW type, so $A$ and $F$ have CW type \cite[Theorem~2]{Schon}.
Right translation on $w$ gives $v(yg)=v(y)g$ strictly.

It remains to check rationality. For $Z=E,B$ set $D_Z=\fib(\eta_Z)$.
The product description of completion and the arithmetic square for
nilpotent spaces \cite[Corollary 11.1.3 and Theorem 13.1.4]{MP},
applied with the set of all primes, give
\[
 D_Z\simeq\fib\bigl(Z_{\Q}\longrightarrow(\wh Z)_{\Q}\bigr).
\]
Each $Z$ is simply connected and local at the set of all primes.
The theorem for spaces requires no finite generation hypothesis
\cite[p.~190, before Theorem 13.1.4]{MP}. We rationalize the whole
product, using a CW approximation if needed. For $n\ge2$, $\pi_nD_Z$
is an extension of a kernel by a cokernel of maps of rational vector
spaces. Multiplication by every positive integer is thus invertible.

Compute the total homotopy fiber of \eqref{square} in the two possible
orders. Commutation of homotopy limits gives, on underlying spaces,
\[
 A\simeq\fib(F\to K)\simeq\fib(D_E\to D_B).
\]
The same kernel and cokernel argument shows that $\pi_n A$ is a
rational vector space for $n\ge2$. As $c\ge3$, $A$ is simply connected
and hence rational \cite[Theorem 6.1.1]{MP}. The action and the map
$v$ were constructed before these identifications.
\end{proof}

For a rational homology equivalence $m\colon M\to N$ of connected CW
complexes and any simply connected rational space $Y$, we have a bijection
\begin{equation}\label{local}
 m^*\colon[N,Y]\longrightarrow[M,Y].
\end{equation}
Indeed, \cite[Theorem 6.1.1(iii), (ii)]{MP} gives the based assertion
without a finite type assumption. We use free homotopy classes here.
They agree with based classes in pointed CW models since $\pi_1Y=0$
\cite[Lemma 1.4.2]{MP}. In particular we may take $Y=A$ and compose
a homotopy in $A$ with $v$ to obtain an ordinary homotopy in $F$. We have used neither a comparison between $K$ and the completion
of $F$ nor a principle detecting nullity from all localizations.
For a factorization of generalized evaluation maps after rationalization
when the target is a finite nilpotent complex, see F\'elix and Lupton
\cite[Theorem 1.6]{FL}.

\section{Multiplication and the last sphere}\label{endpoint}

\begin{lemma}\label{spheres}
There are based maps $\gamma_j\colon (S^{r_j},*)\to (G,1)$, with
$r_1\le\cdots\le r_k=d_q$ odd, for which
\[
 m\colon M=\prod_{j=1}^k S^{r_j}\longrightarrow G,\qquad
 m(u_1,\ldots,u_k)=\gamma_1(u_1)\cdots\gamma_k(u_k)
\]
is a rational homology equivalence. If $q\ge5$, the largest degree
occurs exactly once.
\end{lemma}

\begin{proof}
The polynomial generators of $H^*(B;\Q)$
\cite[Chapter 7]{BCM} and the resulting rational homotopy degrees
of $G$ are as follows, counting multiplicities.
\[
 \begin{array}{c|l|l}
 q&\text{generators on }B&\text{degrees on }G\\ \hline
 2n+1&p_1,\ldots,p_n&4j-1\ (1\le j\le n)\\
 2n&p_1,\ldots,p_{n-1},e_{2n}&4j-1\ (1\le j<n),\quad 2n-1
 \end{array}
\]
Indeed $|p_j|=4j$ and $|e_{2n}|=2n$. Represent the generators by a map
from $B$ to the product of the corresponding $K(\Q,2s)$. The rational
cohomology of each factor is polynomial on its fundamental class, so
this map is a rational cohomology equivalence of simply connected
spaces. It induces an isomorphism on rational homotopy groups.
Looping gives the last column and proves \eqref{degrees}. For $2n\ge6$
one has $4n-5>2n-1$.

Choose the $\gamma_j$ to represent a rational homotopy basis, clearing
denominators separately. Each odd sphere has just one rational homotopy
degree. Since $\gamma_j(*)=1$, the restrictions of $m$ to the coordinate
spheres are exactly the chosen maps. This gives an isomorphism on
rational homotopy groups even in repeated degrees. In degree one
$\pi_1G=\Z/2$ for $q\ge3$ disappears rationally, while for $q=2$
we may take the identity of the circle. The spheres are simple spaces,
as is the connected group $G$ by \cite[Corollary 1.4.5]{MP}. Thus $M$
and $G$ are nilpotent and rational Whitehead applies
\cite[Theorem 6.1.2]{MP}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
It suffices to prove free nullity. Indeed $G$ is well pointed and
the action of $\pi_1 F$ on based classes fixes the constant class
\cite[Lemma 1.4.2]{MP}. The smooth assertion follows from the abstract
one by Lemma~\ref{discretelift}, since $E_q$ is simply connected under
the stated hypothesis. For $q\le4$ the section
assumption is unnecessary. For $q=2,3$ the source has dimension $d_q$,
so every map to $F$ is null.

In rank four use the product argument of Hurder
\cite[Proposition 3.1]{Hproduct} and Vogt \cite[F.2.1]{Langevin}.
Identify $\R^4$ with the quaternions. The map
\[
 S^3\times\SO(3)\longrightarrow\SO(4),\qquad (u,h)\longmapsto L_u h,
\]
uses left multiplication and the stabilizer of $1$. Its inverse sends
$g$ to $(g(1),L_{g(1)}^{-1}g)$. Both orbit restrictions contract to
$x$ by $3$-connectivity. Right multiply the first contraction by $h$
and then apply the second.

Now let $q\ge5$ and let $F$ be $c$-connected with $c\ge d=d_q$.
In Lemma~\ref{lift} choose $y\in A$ and write $a(g)=yg$.
We may take $x=v(y)$, so $i=va$. If $a\gamma_j$ contracts to $y$
by $H_j$, then after the preceding factors have been removed one can
remove the $j$th factor by the homotopy
\[
 (u_1,\ldots,u_k,t)\longmapsto
 H_j(u_j,t)\,\gamma_{j+1}(u_{j+1})\cdots\gamma_k(u_k).
\]
This is Hurder's contraction \cite[\S2]{Hproduct} applied to sphere
maps. The endpoints agree with the successive products because $A$
has an actual right action. No interchange of factors is needed.

If $c>d$, each $a\gamma_j$ contracts in the $(c-1)$-connected space $A$.
Consequently $am\simeq *$ and \eqref{local} gives $a\simeq *$.
Composition with $v$ contracts $i$.

Suppose $c=d$. By Lemma~\ref{spheres} only the final sphere can
remain. With $\rho\colon M\to S^d$ the last projection, we obtain
\[
 am\simeq(a\gamma_k)\rho .
\]
Let $\eta\colon S^d\to S^d_{\Q}$ be rationalization. Apply \eqref{local}
to $m$ with target $S^d_{\Q}$ and to $\eta$ with target $A$. This gives
$u\colon G\to S^d_{\Q}$ and $b\colon S^d_{\Q}\to A$ satisfying
\[
 um\simeq\eta\rho,\qquad b\eta\simeq a\gamma_k .
\]
It follows that $bum\simeq am$, and \eqref{local} gives $a\simeq bu$.
We have obtained a factorization up to ordinary homotopy
\begin{equation}\label{factor}
 i\simeq vbu\colon G\xrightarrow{u}S^d_{\Q}
           \xrightarrow{b}A\xrightarrow{v} F .
\end{equation}
Specifying $u$ by its pullback along $m$ avoids any choice of a
cohomology generator modulo decomposables.

Model $S^d_{\Q}$ by the unreduced mapping telescope
\[
 T=\operatorname{Tel}\bigl(S^d\xrightarrow{2}S^d
             \xrightarrow{3}S^d\xrightarrow{4} S^d\longrightarrow\cdots\bigr)
\]
of cellular maps of the indicated degrees. Let $h$ be its height,
starting at zero. Each initial segment $T_N=h^{-1}([0,N-1])$ is a finite subcomplex and
deformation retracts onto its last sphere $S^d_N$. Every loop has
bounded height, so $T$ is simply connected since $d\ge2$. Taking
the direct limit gives reduced integral homology only in degree $d$,
where it is $\bigcup_{N\ge1}(1/N!)\Z=\Q$. Thus $T$ is rational
\cite[Theorem 6.1.1]{MP} and the first sphere includes by a rational
homology equivalence.

Choose continuous representatives in \eqref{factor} using this model.
Compactness of $G$ bounds $hu$, so $u$ factors continuously through
some $T_N$ with its subspace topology. Retracting to $S^d_N$ gives
$f\colon G\to S^d_N$ with $a\simeq (b|_{S^d_N})f$. The restriction
of $vb$ to this sphere contracts since $\pi_dF=0$ at every basepoint
of the path-connected space $F$. Hence $i\simeq *$. No compatible
choice of contractions on successive stages is needed.
\end{proof}

\begin{proposition}[Sharpness for general maps]\label{sharp}
For every $q\ge3$ there is a map to $B\SO(q)$ whose homotopy fiber
is $(d_q-1)$-connected and whose completions are equivalences at
every prime, but whose connecting orbit is essential.
\end{proposition}
\begin{proof}
Set $d=d_q$ and $k=\lfloor(q-1)/2\rfloor$, so $4k=d+1$.
Let $E$ be the homotopy fiber of the rational Pontryagin class
$P=p_k\colon B\to K(\Q,d+1)$. Take its projection $\nu\colon E\to B$.
Its fiber $K(\Q,d)$ is $(d-1)$-connected and rational, hence has zero
reduced mod-$p$ homology at every prime. The Serre spectral sequence
makes $\nu$ a mod-$p$ homology equivalence for every $p$. On the other
hand the connecting map is $\Omega P$ up to sign. In particular $q=3,4$ give
$k=1$, $d=3$ and $P=p_1$. In every case the connecting map is nonzero on
$\pi_d\otimes\Q$ because $P$ is one of the polynomial coordinates
used in Lemma~\ref{spheres}.
\end{proof}

This example concerns the abstract hypotheses. It gives no lower bound
on the connectivity needed for a particular Haefliger classifier.

\section{Identifying the framed fiber}\label{models}

Hypothesis (S) allows both signs of the Jacobian determinant.
Our criterion uses orientation-preserving germs.
For the germ groupoid and its fat realization, see
\cite[Example 2.6 and Definitions 2.6 and 3.1]{Car}.
Levelwise weak equivalences induce weak equivalences on fat realizations
\cite[Theorem 2.2]{ERW}. For a Lie group the degeneracies are closed
cofibrations, so the fat and ordinary classifying spaces agree up to
homotopy \cite[Proposition A.1(iv)]{Segal}. For germ groupoids we keep
the fat model throughout.

The nerve levels are subspaces of finite products of locally Euclidean
spaces. Their products with simplices are first countable, hence
sequential. Disjoint unions and quotients preserve sequentiality.
Thus the resulting fat realizations are compactly generated
in the non-Hausdorff convention of \cite[Convention 1.5]{ERW}.
Compactly generating the entire path-fiber subspace preserves maps
from compact Hausdorff spaces, including spheres and their cylinders,
so it preserves all homotopy groups and path components.

\subsection*{The external statement}
In the revision specified in \cite{Smooth}, the type
\texttt{PlainHaefliger.Question} in \cite{Plain} asserts, for all natural
numbers $q,i$ with $i\le 2q$, that the $i$th homotopy group of
\texttt{Framed} at the stated basepoint is a subsingleton.
The origin with constant framing path gives the basepoint.
In positive degrees these are the usual cubical homotopy groups
relative to the boundary. Degree zero tests path components by
\href{https://github.com/leanprover-community/mathlib4/blob/274ed6d67d9b226c557813b9ce437574cccdce11/Mathlib/Topology/Homotopy/HomotopyGroup.lean#L487}{\texttt{HomotopyGroup.pi0EquivZerothHomotopy}}.
The project reports \texttt{PlainHaefliger.solution} with this type \cite{Sol}.
The source uses Lean 4.34.0-rc1 and mathlib revision
\texttt{274ed6d6}. The notation \texttt{ContDiffOn} at order $\infty$
means smoothness on the indicated open set.

We treat (S) as an external hypothesis. We cite the unsigned manuscript
\cite{Smooth} by its repository name. Its project supplies a build log and checks against a
separately exported statement \cite{Sol}. Our comparison identifies
the mathematical content of that statement. We do not give an
independent proof of (S) or claim a fresh compilation of the project.

\begin{lemma}\label{nerve}
For the full groupoid $\Gamma_q^\infty$ of smooth germs,
\texttt{Framed} in \cite{Plain} is the path-space homotopy fiber of
$B\Gamma_q^\infty\to B\GL_q(\R)$ over the linear vertex.
\end{lemma}
\begin{proof}
Identify the Euclidean space indexed by $\{1,\ldots,q\}$ with $\R^q$.
The chart type in \cite{Plain} requires smoothness on the open source
and smoothness of the inverse on the open target. Its samples form the
disjoint union of the chart domains. The quotient for arrows identifies
samples at the same point precisely when their maps agree near that
point. For charts $f,g$, the locus on which $[f]_x=[g]_x$ is open.
Thus each chart domain maps openly and homeomorphically to its image,
with inverse given by the source. These images give the \'etale
topology. In these charts inversion sends $[f]_x$ to
$[f^{-1}]_{f(x)}$ and composition sends a composable pair
$([f]_x,[g]_{f(x)})$ to $[g\circ f]_x$. These formulas are continuous
on the chart and on the subspace of composable pairs, respectively.
The derivative $Df_x$ varies continuously and is invertible.

A germ $k$-simplex records objects $x_i$ and all arrows $a_{ij}$ with
$a_{ii}=1$ and $a_{i\ell}=a_{j\ell}a_{ij}$. Thus $a_{ji}=a_{ij}^{-1}$.
Projection onto consecutive arrows is a homeomorphism onto the usual
nerve space, with inverse given by composition, inversion and units.
In degree zero retain $x_0$, whose identity germ varies continuously
in the identity chart. The same equations in the linear nerve force
two-sided matrix inverses, and inversion is continuous on $\GL_q(\R)$
with its matrix subspace topology. These identifications commute with
deleting vertices and with differentiation.

The two quotients used for realization identify insertion of a zero
barycentric coordinate with the corresponding face. There are no
degeneracy identifications. The normal map keeps the weights and
differentiates the arrows. Finally \texttt{Framed} consists of pairs
$(z,\lambda)$ with $\lambda(0)=\nu(z)$ and $\lambda(1)$ the linear
vertex, using compact-open paths. This is the asserted model.
\end{proof}

\subsection*{Passing to the chosen orientation}
\begin{lemma}\label{orientation}
For $q\ge1$ the inclusion of positive germs and positive matrices
induces a weak equivalence on the homotopy fibers of the derivative.
Consequently the space in Lemma~\ref{nerve} and $F_q$ have the same
weak homotopy type.
\end{lemma}
\begin{proof}
Before orthogonal reduction,
\href{https://github.com/Rshin2024/haefliger-thurston/blob/cbe0e7a354566a414afcb8fab6786ef5f8e30e67/proof/Smooth-HT.tex#L12258-L12319}{Section~23.2} of \cite{Smooth}
exhibits the positive fiber as a strong deformation retract of the full one.
See the
\href{https://github.com/Rshin2024/haefliger-thurston/blob/cbe0e7a354566a414afcb8fab6786ef5f8e30e67/proof/orientation/PlusGermFinal.lean#L33-L49}{separate orientation supplement}
and \cite[\S2]{Frame}. We give a direct double-cover proof.

Write $\mathcal G=\Gamma_q^\infty$ and let $\mathcal L$ be the
one-object groupoid of $\GL_q(\R)$. Use the locally constant
determinant sign $\sigma$, taken after differentiation for germs.
Form the signed groupoid $\widetilde{\mathcal G}$ by replacing an
object $x$ by $(x,\epsilon)$ with $\epsilon=\pm1$ and an arrow $a:x\to y$
by an arrow
\[
 (x,\epsilon)\longrightarrow(y,\sigma(a)\epsilon).
\]
Do the same for $\mathcal L$. Differentiation gives a square
\[
\begin{array}{ccc}
 B\widetilde{\mathcal G}&\longrightarrow&B\widetilde{\mathcal L}\\
 \downarrow&&\downarrow\\
 B\mathcal G&\longrightarrow&B\mathcal L .
\end{array}
\]

We show that this is a pullback square of double covers. Fix $0<u<1$. For weights
$t_0,\ldots,t_k$ put $P_j=\sum_{i<j}t_i$. Where $P_j<u<P_{j+1}$,
mark vertex $j$. This condition singles out a locally constant index.
Inserting a zero weight repeats a partial sum and preserves the
marked vertex. Thus the locus where a mark exists is saturated and
open, and its image $W_u$ is open. These sets cover as $u$ varies.

The sign $\epsilon$ at the mark determines every sign by
$\epsilon_m=\sigma(a_{jm})\epsilon$. Reading the sign and reconstructing
the lift commute with deletion of zero-weight vertices. Both operations descend
continuously since restriction to a saturated open set and product
with a discrete space preserve quotient maps. They trivialize each
cover over $W_u$. Differentiation preserves weights and signs, so in
these charts the map to the pullback is the identity on
$W_u^{\mathcal G}\times\{\pm1\}$. Hence the square is a pullback.

In particular, forgetting signs gives a pointed homeomorphism from
the upper path fiber over the positive vertex to the lower one.
Indeed, given $(z,\lambda)$ below,
lift $\lambda$ uniquely to $\widetilde\lambda$ with prescribed positive
endpoint. The pair $(z,\widetilde\lambda(0))$ determines the germ lift
by the pullback. To see continuity, lift the family
$(\lambda,s)\mapsto\lambda(1-s)$ starting at the positive vertex,
then reverse time and use compact-open adjunction. Covering homotopy
lifting here only requires subdividing the interval into pieces in
evenly covered sets, a subdivision valid for all nearby paths.
The origin with constant path lifts to the positive origin with
constant path.

The full subgroupoids on positive objects are $\Gamma_q^{+,\infty}$
and $\GL_q^+(\R)$. Restricting germ charts to the open locus of
positive determinant gives the oriented germ topology.
Both inclusions are equivalences on classifying spaces. To see the
compatibility, fix a linear reflection $R$. Move a negative object
$(x,-)$ to $(Rx,+)$ by the germ of $R$ at $x$, and use the identity
on positive objects. Conjugating arrows by these chosen arrows at
their ends gives a continuous retraction functor. The chosen arrows
give a natural isomorphism from the identity to the composite with
the inclusion. The identical construction for matrices uses $R$
itself, so the two natural isomorphisms commute with differentiation.
The prism construction gives homotopies on fat realizations
\cite[Lemma 1.15]{ERW}.

The inclusions preserve the chosen vertices and form a strictly
commuting square with the derivative. Since both are homotopy
equivalences on classifying spaces, homotopy invariance of homotopy
fibers gives a weak equivalence on the fibers. This uses only the based square.
The prism homotopy itself can trace an identity edge at the
basepoint in fat realization. Composing with the homeomorphism
above proves the first assertion.

The inclusion $\SO(q)\to\GL_q^+(\R)$ is a homotopy equivalence by
polar decomposition. The induced map of classifying spaces is therefore a weak
equivalence between spaces of CW type, hence a homotopy equivalence.
After postcomposing the positive derivative classifier with a
homotopy inverse, the pullback of a
numerable universal principal $\SO(q)$-bundle models the homotopy
fiber since the bundle is a fibration with contractible total space.
This proves the second assertion. Only connectivity is transferred,
so no equivariant comparison of fibers is needed.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{all}, smooth case]
Lemmas~\ref{nerve} and~\ref{orientation} turn (S) in codimension $q$
into $\htq$. Now Corollary~\ref{ht} contracts the entire smooth orbit.
The change of regularity and the splitting are proved next.
\end{proof}

\section{Consequences and comparison with earlier work}\label{applications}

\paragraph{Change of regularity.}
For a positive integer $r$ the inclusion of smooth germs in $C^r$
germs is a continuous functor $\Gamma_q^{+,\infty}\to\Gamma_q^{+,r}$.
Indeed, let $U_\psi$ be a basic open set of germs of a local $C^r$
diffeomorphism $\psi$. If a smooth germ $[\phi]_z$ maps into $U_\psi$,
then $\phi$ and $\psi$ agree on a neighborhood $V$ of $z$. The smooth
basic open set $U_{\phi|_V}$ maps into $U_\psi$. The derivatives agree,
so using the same homotopy inverse $B\GL_q^+(\R)\to B$ gives an
equivariant comparison of the principal bundle models. Composing with
this map takes a smooth contraction to a $C^r$ contraction. Under (S) this gives the finite regularity assertion
of Theorem~\ref{all}. Applied instead to the classical rank-six argument,
it proves Corollary~\ref{six} independently of (S), even at the
critical regularity $r=q+1=7$ excluded from Mather's classical
perfectness theorem. No connectivity claim about $F_q^r$ for finite
$r$ is needed. For $r=1$ the framed fiber is already
weakly contractible by Tsuboi's theorem \cite{Tsuboi}.

For $q\ge2$, it suffices to supplement the classical smooth bound with
\[
 \pi_j(F_q)=0 \qquad(q+2\le j\le d_q).
\]
This follows from Theorem~\ref{main} and the same change of regularity.

\paragraph{Loop spaces and suspension lifts.}
A choice of null-homotopy of the connecting map identifies its
homotopy fiber, over $\Omega B$, with the homotopy fiber of a constant
map. Thus in Theorems~\ref{main} and~\ref{all} we have an equivalence
of spaces over $\Omega B$
\[
 \Omega E\simeq\Omega B\times\Omega F\simeq\SO(q)\times\Omega F .
\]
The resulting section of $\Omega\nu$ lifts the adjoint of any based
map $\Sigma Y\to B$ from a suspension of a based CW complex. Adjunction
gives a homotopy lift $\Sigma Y\to E$. This is the splitting considered
by Hurder \cite[Conjecture 3.4]{Hproduct}. For suspension lifts
under his subgroup hypothesis see \cite[Corollary 1.4]{Hproduct}.
The splitting is one of spaces. For the obstruction to an
$H$-space equivalence see \cite[Remark 1.2]{Hproduct}.
This proves the remaining claim of Theorem~\ref{all}.

\paragraph{Hurder's questions.}
Hurder works in class $C^2$ in \cite[\S14]{Hproblems}. Under (S)
the case $r=2$ of Theorem~\ref{all} answers Problems 14.3 and 14.6.
The orbit induces zero on reduced homology with arbitrary coefficients
(Problem 14.7). In rank five the composite $S^7\to\SO(5)\to F_5^2$
extends over a disk (Problem 14.8). The integrable homotopy in
Problem 14.4 is a separate question.

\paragraph{The scope of the criterion.}
In the smooth case Hurder proved the result through codimension four
\cite[Proposition 3.1]{Hproduct}. With the stronger bound in (S),
the case $q\le5$ already follows by dimension since
$\dim\SO(q)=q(q-1)/2\le2q$. This is the single-subgroup case
of \cite[Theorem 1.1 and \S2]{Hproduct}. Vogt observed that the generator
degrees in rank six suffice for vanishing on reduced homology in
characteristic zero \cite[F.2.3]{Langevin}. Corollary~\ref{six}
contracts the map itself.

The author's preprints report geometric proofs of ordinary nullity
in rank five \cite{Q5}, ranks seven and eight \cite{Q78}, and ranks
ten and twelve \cite{Q1012}. Together with Corollary~\ref{six},
these arguments cover $q=5,6,7,8,10,12$ without the smooth Haefliger--Thurston conjecture.
In particular the argument of \cite{Q5} also gives an answer to
Problem 14.8 without (S). The proofs here are independent of those
preprints.

The public manuscript \cite{Frame}, already
in its 19 December version, states an orbit theorem for arbitrary
continuous $\SO(6)$-actions on $12$-connected spaces. Its application
to smooth foliations assumes the Haefliger--Thurston bound and gives
ordinary nullity through rank six and vanishing on reduced integral
homology in every rank. It also records the dimension argument
through rank five and the transfer to $C^2$. Section~10 of the
20 December revision gives the loop space splitting through rank six.
Our argument uses the completed sections, which are extra data
for a general action. It needs only
$7$-connectivity in rank six and gives the rankwise implication of
Corollary~\ref{ht} in all dimensions.

\paragraph{A qualification about the historical formulation.}
Immediately before F.2.5 in \cite{Langevin}, Vogt states an equivalence
between F.2.1 and rational injectivity of $\nu_q^*$ through degree $2q$,
referring jointly to Petro and to Hurder's F.5.4. Under $\htq$ that
injectivity follows from the Serre spectral sequence. A converse
from injectivity to orbit nullity for the smooth classifier in a fixed
rank would therefore also give Corollary~\ref{ht}. The intended
quantifiers are unclear. The same list records nullity in rank four
under F.2.1 but presents the degree-eight test in rank four as open
under F.2.5--F.2.6. The product argument following F.5.4 goes from a lifting
problem to injectivity. Compare \cite[Problems 14.3--14.6]{Hproblems}.
Item [40] in \cite{Langevin} lists a 1982 University of North Carolina
thesis by J.~Petro. A related \href{https://mathgenealogy.org/id.php?id=20554}{catalogue entry}
lists John Petro, \emph{On the Cohomology of Haefliger's Classifying
Space}, Temple University, 1981. We have not identified the two
records or verified the contents of the thesis. The later formulation in \cite[Question 9.2]{NY}
discusses consequences of an affirmative answer in all ranks.
We have not verified a fixed-rank converse in the cited sources.

Our proof is independent of such a converse. In rank six,
$7$-connectivity gives rational injectivity through degree eight
by the Serre spectral sequence. The argument for Corollary~\ref{six}
requires neither the degree-ten test on $p_1e_6$ nor the degree-twelve
independence test on $p_1^3,p_1p_2,e_6^2$. The all-codimension application in Theorem~\ref{all}
uses (S) separately from this classical argument.

\end{document}